\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=30mm,right=30mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,needspace,hyperref}
\definecolor{links}{HTML}{0057B8}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,pdftitle={Power bounded operators without nontrivial closed real invariant subspaces},pdfauthor={Yaashaa Golovanov},pdfsubject={Preprint 0.7, 2026-12-24a. Real cyclicity and invariant subspaces},pdfkeywords={Real invariant subspace, power bounded operator, cyclic vector, contraction}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\DD}{\overline{\mathbb D}}
\newcommand{\ii}{\mathrm i}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle in Honor of\par
  Vladimir Arnold and Jerrold Marsden\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\title[Power bounded operators and real invariant subspaces]{Power bounded operators without nontrivial\\closed real invariant subspaces}
\author{Yaashaa Golovanov}
\date{24 December 2026}
\begin{document}
\begin{abstract}
In Problem~4.8 of \emph{Orbits of operators}, V.~M\"uller asks
whether every power bounded operator of spectral radius one on
a complex Hilbert space has a nontrivial closed real invariant
subspace. The online version of the problem assumes that $1$
belongs to the spectrum. We answer both questions in the
negative, even for a contraction with spectrum $\{1\}$.

On a separable infinite-dimensional complex Hilbert space we
construct a contraction for which the real linear span of the
orbit of every nonzero vector is dense. Starting with a
contraction of Kmita and Lizama, we use a change of variable
involving a fourth root to pass from complex to real cyclicity
while preserving the spectrum $\{1\}$.

We also give a direct construction, independent of their
existence theorem. It gives an operator $A$ with the same
density property, $1\in\sigma(A)$ and
$\sup_{m\ge0}\|A^m\|<2$. In this construction we first bound
initial averages of squared orbit norms for an auxiliary
operator $T$. The passage to $A=I-(I-T)^{1/2}$ gives the
power bound, while $T=2A-A^2$ preserves real cyclicity.
\end{abstract}
\maketitle

\section{From an invariant cone to a real subspace}\label{intro}

Let $A$ be a bounded complex linear operator on a complex Hilbert
space $\HH$. Write $\sigma(A)$ for its complex spectrum and $r(A)$
for its spectral radius. Suppose that $1\in\sigma(A)$ and that
$A$ is power bounded, that is, $\sup_{m\ge0}\|A^m\|<\infty$,
where $A^0=I$ is the identity. The spectral radius formula gives
$1\le r(A)=\lim_{m\to\infty}\|A^m\|^{1/m}\le1$.

M\"uller \cite[Theorem~4.7]{Mr} proved that such an $A$ leaves
a nonzero proper closed positive cone invariant. The cone is closed
under addition and multiplication by nonnegative scalars. Can we
also require closure under multiplication by $-1$?

This is Problem~4.8 in M\"uller's online text \cite[p.~14]{Mr}.
The published version \cite[Problem~4.8, p.~68]{M} assumes
$r(A)=1$ in place of $1\in\sigma(A)$. A counterexample with
$1\in\sigma(A)$ answers both questions.

All closures are in norm. The complex inner product is linear in
the first variable. On the underlying real Hilbert space we use
$\Re\ip{x}{y}$. A real invariant subspace is a real linear subspace
$M$ with $AM\subseteq M$. It is nontrivial if $\{0\}\ne M\ne\HH$.

For $x\ne0$ the real polynomial orbit $\{p(A)x:p\in\RR[z]\}$
is the real span of $(A^kx)_{k\ge0}$. Its closure $M_x$ is
invariant since $Ap(A)x=(zp)(A)x$ and $A$ is continuous.
Every closed real invariant subspace containing $x$ contains $M_x$.
We call $x$ cyclic over $\RR$ if $M_x=\HH$, and define cyclicity
over $\CC$ by using $\CC[z]$ instead. Thus $A$ has no nontrivial
closed real invariant subspace precisely when every nonzero vector
is cyclic over $\RR$.

We give two proofs of the following theorem. The first,
using Kmita and Lizama~\cite[Theorem~A]{KL}, gives a contraction
with spectrum $\{1\}$. The bound in the statement is the one
we obtain in the direct construction.

\needspace{6\baselineskip}
\begin{theorem}\label{main}
There is a bounded complex linear operator $A$ on a separable
infinite-dimensional complex Hilbert space $\HH$ such that
\[
 1\in\sigma(A),\qquad r(A)=1,\qquad
 \sup_{m\ge0}\|A^m\|\le\sqrt{3/2}\,(\sqrt2+1/16)<2 .
\]
For every $0\ne x\in\HH$ the set $\{p(A)x:p\in\RR[z]\}$ is dense
in $\HH$. In particular, the only closed real invariant subspaces
of $A$ are $\{0\}$ and $\HH$.
\end{theorem}

\needspace{5\baselineskip}
For the operator in Theorem~\ref{main}, choose $x\ne0$ in
M\"uller's invariant cone. Polynomials with nonnegative coefficients
send $x$ into the cone. With real coefficients the values are dense
in $\HH$.

\subsection*{Origins of the investigation and related work}
Had it not been for the questions Mostafa Mbekhta posed in
the \emph{Journal of Functional Analysis}~\cite{MB} and for his
work with Catalin Badea~\cite{BM}, I might never have come across
Vladimir M\"uller's Problem~4.8. The work of these three
mathematicians has shaped nearly a decade of my scientific life.

I learnt of both sets of problems at about the same time.
The connection with the invariant subspace problem drew me first
to Mbekhta's questions. Around August 2025, with the experience
gained from that work, I began to pursue both sets side by side.

In early October 2026 I was seeking an affirmative answer to
Problem~4.8. For a power bounded $A$ with $1\in\sigma(A)$ on an
infinite-dimensional complex Hilbert space, could I find nonzero
$x,y$ such that
\[
                 \Re\ip{A^n x}{y}=0\qquad(n=0,1,2,\ldots)?
\]
Such a $y$ is orthogonal over $\RR$ to $M_x$, so $M_x$ is proper.
Conversely, a nonzero proper closed real invariant subspace supplies
$x$ and its real orthogonal complement supplies $y$.

For fixed $x\ne0$ and each $N\ge1$ I could take a unit vector
$y_N$ orthogonal
over $\RR$ to $x,\ldots,A^{N-1}x$. Each equation holds eventually,
so every weak subsequential limit solves them all. How could I
choose $x$ and the $y_N$ so that such a limit would be nonzero?

Until late November I had worked on Problem~4.8 entirely on my
own. It was M\"uller and Tomilov's preprint~\cite{MT} on the
AI solution of the hyperinvariant subspace problem that first
encouraged me to involve ChatGPT (Astra).

On 1 December I submitted to arXiv two papers~\cite{GM,Left}
giving negative answers to Mbekhta's Problems~2--7. Once they
appeared, I devoted more time to Problem~4.8 and to the real
Hilbert space question arising from Problem~3.8
\cite[Section~4]{MV}. The latter led me to an operator on a real
Hilbert space for which each vector returns arbitrarily close to
itself at arbitrarily large times, although the complexification
has an orbit whose norm tends to infinity
\cite[Theorem~1 and Section~7]{GL}.

In early December I was still looking for those two vectors.
The preprints that followed, especially Badea's~\cite{B} and
his joint work~\cite{BCNR}, were a turning point for me. I began
working closely with ChatGPT (Astra) to see how much further I could get
with problems I had lived with for years. Could I construct a power
bounded $A$ with $1\in\sigma(A)$ for which \emph{no} such pair exists?

I used the coupled blocks of~\cite{Anthropic} in the form
developed in~\cite{BCNR} and the phase $e^{\ii\pi/4}$ from
Badea~\cite[Section~4.b]{B}. Both signs of this phase square to
$\ii$. For an auxiliary operator $T$ I could bound the averages
of $\|T^kx\|^2$ over $0\le k<N$ uniformly in $N$ and in unit
vectors $x$. Long shifts gave unit vectors $b$ with $\|(T-I)b\|$
arbitrarily small. The substitution $A=I-(I-T)^{1/2}$ gave the
power bound and preserved $1$ in the spectrum. This led to the
first proof on 14 December.

For this $A$ the difficulty I had met in October is unavoidable.
For every $x\ne0$ and every choice of the $y_N$ above, $y_N\to0$
weakly. For $w\in\HH$ and $p\in\RR[z]$, Cauchy--Schwarz gives
$|\Re\ip{w}{y_N}|=|\Re\ip{w-p(A)x}{y_N}|\le\|w-p(A)x\|$ for all sufficiently large $N$,
since $p(A)x$ is then in the real span of $x,\ldots,A^{N-1}x$.
By Theorem~\ref{main} the right side can be made arbitrarily small.
Taking $\ii w$ in place of $w$ deals with the imaginary part.

Could I pass from complex to real cyclicity for the contraction
$S$ of Kmita and Lizama~\cite[Theorem~A]{KL} without losing
the spectral point $1$? On 16 December I obtained a second proof
using $C=I-D/2$, where $D=e^{\ii\pi/4}(I-S)^{1/4}$. On 17 December
I replaced a resolvent argument by $D^2(I-S)^{1/2}=\ii(I-S)$.
Section~\ref{short} uses $D^2=\ii(I-S)^{1/2}$ directly. I have
put this shorter proof first.

\subsection*{Two ways to obtain real cyclicity}
Even if every nonzero vector is cyclic over $\CC$, there may be a
proper closed real invariant subspace. For the identity on $\CC$,
the complex span of the orbit of $1$ is $\CC$ and its real span
is $\RR$. The difficulty is to recover multiplication by $\ii$
using only real coefficients.

For a bounded operator $C$ on $\HH$ with $1\in\sigma(C)$, for every $p\in\RR[z]$ polynomial
spectral mapping gives
\[
 \|p(C)-\ii I\|\ge |p(1)-\ii|\ge1 .
\]
How much of the action of $\ii I$ do we need? Suppose $S$ has
every nonzero vector cyclic over $\CC$ and is a real polynomial
in $C$. In a nonzero closed real $C$-invariant subspace $M$ it
suffices to find \emph{one} nonzero vector $v$ such that both
$v$ and $\ii v$ belong to $M$. Indeed, $M$ is $S$-invariant, so
it contains $p(S)v+q(S)(\ii v)$ for all $p,q\in\RR[z]$.
These vectors form the complex polynomial orbit of $v$.
Section~\ref{short} finds such a pair and completes the first proof.

For the direct proof we return to the orthogonality question.
Given unit vectors $\xi,\zeta$, we want a real polynomial $p$
with $\Re\ip{p(T)\xi}{\zeta}>0$ for the auxiliary operator $T$.
A complex coefficient could turn a nonzero inner product into
a positive one. We shall approximate the actions of many such
complex polynomials on orthogonal copies by the action of one
real polynomial. The approximation must be good enough to keep
the sum of the real parts positive.

The price of this freedom is that some powers of our finite
operators can be large. Section~\ref{root} shows why a bound on
initial quadratic means will suffice. Sections~\ref{array}
and~\ref{tests} construct a finite shift with this bound and
show how to approximate two independently prescribed polynomial
actions.
Sections~\ref{limit} and~\ref{paths} pass to the limit and combine
the actions on many copies. The direct proof uses no existence
theorem for operators without invariant subspaces.

\section{A contraction with singleton spectrum}\label{short}

Kmita and Lizama \cite[Theorem~A]{KL} give a contraction $S$
on a separable infinite-dimensional complex Hilbert space $\HH$
with $\sigma(S)=\{1\}$ and every nonzero vector cyclic over $\CC$.
The contraction $\ii S$ has spectrum $\{\ii\}$, so it already
meets the spectral radius condition. By \cite[Lemma~4.1]{B},
since the spectrum lies in the open upper half-plane, there are real
polynomials $q_j$ with $q_j(\ii S)\to\ii I$ in norm. If $M$ is a
closed real $\ii S$-invariant subspace, then for $x\in M$ the
vectors $q_j(\ii S)x$ belong to $M$. Their limit $\ii x$ belongs
to $M$ as well. Thus $M$ is complex and invariant under
$S=-\ii(\ii S)$. If $M\ne\{0\}$, complex cyclicity gives $M=\HH$.
The rotation has lost the spectral point $1$.

\subsection*{Keeping the point 1}
We want a change of variable fixing $1$. We also want to get
$S$ back by applying a real polynomial to the new operator.
Taking a root of $I-S$ allows us to undo the change by taking
a power. To obtain the pair $v,\ii v$, use Badea's observation
\cite[Section~4.b]{B} that $\omega=e^{\ii\pi/4}$ satisfies
$\omega^2=\ii$. Consider, for a positive integer $m$ and $a>0$,
\[
 D=\omega(I-S)^{1/m},\qquad C=I-aD .
\]
Here and below we use the principal powers of $1-z$ on the
closed unit disk, with value zero at $1$ for positive exponents.
The polynomial approximation justifying their use is given below.

Two powers of $D$ have different tasks. We have
\[
 D^2=\ii(I-S)^{2/m},\qquad S=I-\omega^{-m}D^m .
\]
In the first identity the factor following $\ii$ is a norm
limit of real polynomials in $S$. In the second we want
$\omega^{-m}$ real. This happens precisely when $4$ divides $m$.
Thus the first choice for this recovery formula is $m=4$.
Then $D^4=S-I$, and the two vectors to try are
$(I-S)^{1/2}x$ and $D^2x$.

Will a fixed $a>0$ make $C$ a contraction? For
$d_m(z)=\omega(1-z)^{1/m}$ and $|z|\le1$, $z\ne1$, expanding
the square gives
\[
 |1-a d_m(z)|\le1
 \quad\Longleftrightarrow\quad
 a\le\frac{2\Re d_m(z)}{|d_m(z)|^2}.
\]
For comparison, the square root would cause trouble even here.
At $z=e^{-\ii t}$, $0<t<\pi$, we have
$1-z=2\sin(t/2)e^{\ii(\pi/2-t/2)}$. For $m=2$ the right side is
$2\sin(t/4)/\sqrt{2\sin(t/2)}$, which tends to zero as $t\downarrow0$.
Thus no positive $a$ passes this disk test for $m=2$.
For $m=4$ the sector estimate used by Kmita and Lizama
\cite[Section~8]{KL} keeps the argument of $d_m$ away from
$\pi/2$ after the rotation. We verify that $a=1/2$ works.

\begin{proposition}\label{shortcut}
Let $S$ be a contraction on an infinite-dimensional complex Hilbert
space $\HH$ with $\sigma(S)=\{1\}$. Suppose every nonzero vector
is cyclic for $S$ over $\CC$. Then
\[
                C=I-\tfrac12 e^{\ii\pi/4}(I-S)^{1/4}
\]
is a contraction with $\sigma(C)=\{1\}$. Every nonzero vector is
cyclic for $C$ over $\RR$.
\end{proposition}

\begin{proof}
Let $\DD=\{z:|z|\le1\}$. For $g$ continuous on $\DD$ and
holomorphic in its interior, uniform continuity gives
$g(rz)\to g(z)$ uniformly on $\DD$ as $r\uparrow1$. For $0<r<1$
the Taylor series of $g(rz)$ has radius at least $1/r$, so its
partial sums converge uniformly on $\DD$. We may therefore take
polynomials $p_j\to g$ uniformly on $\DD$. Since $S$ is a
contraction on a Hilbert space, von Neumann's inequality gives
\[
 \|p_j(S)-p_k(S)\|\le\max_{z\in\DD}|p_j(z)-p_k(z)|.
\]
This makes $g(S)=\lim_jp_j(S)$ well defined in norm, independently
of the approximants. Passing to the limit in sums and products
gives a homomorphism with $\|g(S)\|\le\max_{\DD}|g|$.

For $\alpha>0$ the function $(1-z)^\alpha$ has the stated
continuity at $1$, since its modulus is $|1-z|^\alpha$.
Its Taylor coefficients at zero are real. The approximants
just constructed therefore have real coefficients in this case.

Put $d(z)=d_4(z)$ and $b(z)=(1-z)^{1/2}$.
For $z\in\DD\setminus\{1\}$, $\Re(1-z)>0$, so
\[
 \pi/8\le\arg d(z)\le3\pi/8,\qquad
 |d(z)|\le2^{1/4}<4\cos(3\pi/8).
\]
Indeed $16\cos^2(3\pi/8)=8-4\sqrt2>\sqrt2$.
It follows that $4\Re d(z)\ge4|d(z)|\cos(3\pi/8)\ge|d(z)|^2$,
including $z=1$. Hence
\[
 |1-d(z)/2|^2=1-\Re d(z)+|d(z)|^2/4\le1,
\]
and $C=I-d(S)/2$ is a contraction. With $D=d(S)=2(I-C)$
and $B=b(S)$ the scalar identities $b^2=1-z$ and $d^2=\ii b$ give
\[
 B^2=I-S,\qquad D^2=\ii B,\qquad D^4=S-I,\qquad S=I+16(I-C)^4.
\]
By polynomial spectral mapping each $\lambda\in\sigma(C)$
satisfies $1+16(1-\lambda)^4=1$. Since the spectrum of $C$ is nonempty,
$\sigma(C)=\{1\}$.

Let $M$ be a nonzero closed real $C$-invariant subspace.
Both $D$ and $S$ are real polynomials in $C$, so they leave $M$
invariant. The approximation above gives $B$ as a norm limit
of real polynomials in $S$. By closedness $BM\subseteq M$.
For $0\ne x\in M$ this gives
\[
              v=Bx\in M,\qquad \ii v=D^2x\in M .
\]
If $v=0$, then $(I-S)x=B^2x=0$. The complex orbit span would
be the single line $\CC x$, contradicting cyclicity in $\HH$.
For $p,q\in\RR[z]$, complex linearity of $S$ gives
\[
        (p+\ii q)(S)v=p(S)v+q(S)(\ii v)\in M .
\]
Since $v$ is cyclic over $\CC$, we have $M=\HH$.
Applying this to each closed real orbit span proves the assertion.
\end{proof}

For the contraction $S$ of Kmita and Lizama~\cite[Theorem~A]{KL},
Proposition~\ref{shortcut} gives $r(C)=1$ and
$\sup_{m\ge0}\|C^m\|=1$, since $C^0=I$. Taking $A=C$ proves
Theorem~\ref{main}.

Can we construct an example starting with finite matrices?
The difficulty is to keep control of all powers while allowing
a real polynomial to act differently on different parts of the
space. We first determine how much control of the powers we
can afford to give up.

\section{A power bound from initial quadratic means}\label{root}

For a bounded operator $T$ on a nonzero real or complex Hilbert
space, the initial quadratic mean at a vector $x$ is the square
root of the average of $\|T^kx\|^2$ over $0\le k<N$, where $N$
is a positive integer. We abbreviate sums over this range by
$\sum_{k<N}$. For unit vectors and all such $N$ take the supremum
\[
 M(T)=\sup_{N\ge1,\ \|x\|=1}
       \left(\frac1N\sum_{k=0}^{N-1}\|T^kx\|^2\right)^{1/2}\in[1,\infty].
\]
Suppose $M(T)<\infty$. Taking $N=k+1$ gives
$\|T^k\|\le M(T)\sqrt{k+1}$. Can we average the powers of $T$ to get a
power bounded operator $A$ and still recover $T$ by a real
polynomial in $A$? Recovery would put every real polynomial
orbit of $T$ inside the corresponding orbit of $A$.

\subsection*{Which averages can we estimate?}
Consider a power series $g(z)=\sum_{k\ge1}\beta_k z^k$ with
$\beta_k\ge0$ and $\sum_k\beta_k=1$. For each integer $m\ge1$ write
$a_{m,k}=[z^k]g(z)^m$, where $[z^k]$ denotes the Taylor
coefficient at zero. The coefficients of each power are again
nonnegative and sum to one, by multiplication of absolutely
convergent series at $1$. For a finite set $F$ of indices,
Cauchy--Schwarz gives
\[
 \left\|\sum_{k\in F}a_{m,k}T^kx\right\|^2
 \le \left(\sum_{k\in F}a_{m,k}\right)
        \sum_{k\in F}a_{m,k}\|T^kx\|^2 .
\]
To bound the powers of $A=g(T)$ we are thus led to
$\sum_{k\ge0} a_{m,k}\|T^kx\|^2$.

What we know how to bound is the average up to each $j$.
Take the average of these bounds with weights $a_{m,j}$.
For $u_k=\|T^kx\|^2$ we obtain, by nonnegativity,
\[
 M(T)^2\|x\|^2\ \ge\
 \sum_{j\ge0}a_{m,j}\frac{u_0+\cdots+u_j}{j+1}
 =\sum_{k\ge0} u_k\sum_{j\ge k}\frac{a_{m,j}}{j+1}.
\]
Thus we would like a constant $K$ independent of $m,k$ such that
\begin{equation}\label{dom}
 a_{m,k}\le K\sum_{j\ge k}\frac{a_{m,j}}{j+1}
 \qquad(m\ge1,\ k\ge0).
\end{equation}
The sum starts at $k$. Since $a_{m,j}\to0$ as $j\to\infty$,
we can produce just such a sum by telescoping if
$a_{m,j}-a_{m,j+1}\le K a_{m,j}/(j+1)$.
This is why we shall compute the ratio of successive coefficients.

\subsection*{What can the recovering polynomial be?}
Suppose we require \eqref{dom} and a real polynomial $Q$ satisfying
$Q(g(z))=z$ for $|z|<1$. We have $Q(0)=0$ and, by continuity
along the real radius, $Q(1)=1$. The estimate imposes a third
condition. We claim that $Q'(1)=0$.

Indeed, \eqref{dom} gives $a_{m,k}\le K/(k+1)$. Thus a short
interval far from zero can carry little of the sum. If
$Q'(1)\ne0$, we shall find such an interval carrying nearly
all of it. Differentiating near $r=1$ from the left gives
\[
 g'(r)=1/Q'(g(r)),\qquad
 g''(r)=-Q''(g(r))/Q'(g(r))^3 .
\]
Both derivatives have finite limits, say $\mu$ and $\nu$.
By monotone convergence $\mu=\sum_{k\ge1}k\beta_k\ge1$.
Applying the same argument to the first two derivatives of $g^m$ gives
\[
 \sum_k k a_{m,k}=m\mu,\qquad
 \sum_k k(k-1)a_{m,k}=m\nu+m(m-1)\mu^2.
\]
Using $k^2=k(k-1)+k$ and expanding the square, we get
\[
 \sum_k(k-m\mu)^2a_{m,k}=m(\nu+\mu-\mu^2).
\]
Fix $0<\delta<\mu/(2K+1)$. Outside $|k-m\mu|\le m\delta$
the sum of the coefficients is at most
$(\nu+\mu-\mu^2)/(m\delta^2)$, which tends to zero.
Inside, there are at most $2m\delta+1$ terms, so their sum is at most
\[
 \frac{K(2m\delta+1)}{m(\mu-\delta)}
 \longrightarrow \frac{2K\delta}{\mu-\delta}<1.
\]
This contradicts $\sum_k a_{m,k}=1$ and proves the claim.

The polynomial of least degree with $Q(0)=0$, $Q(1)=1$ and
$Q'(1)=0$ is $Q(u)=2u-u^2$. Solving $(1-g(z))^2=1-z$
with $g(0)=0$ now gives
\[
                    f(z)=1-\sqrt{1-z},
\]
where the square root equals $1$ at zero. This deduction concerns
the particular estimate \eqref{dom} and scalar recovery identity.
We still have to prove the estimate for $f$ and justify the use
of the series at $T$.

For complex spaces Appendix~\ref{comparison} relates the two
calculations above to results of Dungey~\cite[preprint, Theorems~4.1 and~7.2]{D}.
The direct construction needs only the following quantitative lemma.

\begin{lemma}\label{square}
If $M(T)<\infty$, the Taylor series of $f(z)=1-\sqrt{1-z}$ at zero
defines an operator $A=f(T)$ by norm convergence. Then
\[
              T=2A-A^2,\qquad
              \sup_{m\ge0}\|A^m\|\le\sqrt{3/2}\,M(T).
\]
\end{lemma}
\begin{proof}
Fix $m\ge1$ and put $a_k=[z^k]f(z)^m$. Since $f(0)=0$ and
$f'(0)=1/2$, we have $a_k=0$ for $k<m$, and $u=f(z)$ is a
local coordinate with inverse $z=u(2-u)$. For $k\ge m$ the
coefficient of $z^{k-1}$ in the derivative of $f^m$ gives
\[
\begin{aligned}
 k a_k
 &=\operatorname*{Res}_{z=0} m f(z)^{m-1} f'(z)z^{-k}\,dz\\
 &=\operatorname*{Res}_{u=0} m u^{m-1-k}(2-u)^{-k}\,du
   =m[u^{k-m}](2-u)^{-k}.
\end{aligned}
\]
Expanding $2^{-k}(1-u/2)^{-k}$ by the binomial series gives
\[
 a_k=\frac{m}{k}\,2^{m-2k}\binom{2k-m-1}{k-m}
     =m\,2^{m-2k}\frac{(2k-m-1)!}{k!(k-m)!}.
\]
In particular $a_k\ge0$, so monotone convergence as $r\uparrow1$
gives $\sum_{k\ge0}a_k=\lim_{r\uparrow1}f(r)^m=1$. For $k\ge m$,
\[
 \frac{a_{k+1}}{a_k}
 =\frac{(2k-m)(2k+1-m)}{4(k+1)(k+1-m)}
 =1-\frac{3}{2(k+1)}
      +\frac{(m-1)(m-2)}{4(k+1)(k+1-m)} .
\]
The last summand is nonnegative, including $m=1,2$ when it
vanishes. For $j<m$ we have $a_j-a_{j+1}\le0$. Thus for $J\ge k$
\[
 a_k-a_{J+1}=\sum_{j=k}^J(a_j-a_{j+1})
       \le\frac32\sum_{j=k}^J\frac{a_j}{j+1}.
\]
Letting $J\to\infty$ gives $a_k\le\frac32\sum_{j\ge k}a_j/(j+1)$
since $a_{J+1}\to0$. This proves \eqref{dom} with $K=3/2$
without any monotonicity assumption on $(a_j)$.

To prove convergence in operator norm we need the estimate
also for tails. For every vector $x$ and integer $L\ge0$,
reordering the nonnegative majorant gives
\[
 \sum_{k\ge L}a_k\|T^kx\|^2
 \le\frac32\sum_{j\ge L}\frac{a_j}{j+1}\sum_{k=L}^j\|T^kx\|^2
 \le\frac32 M(T)^2\|x\|^2\sum_{j\ge L}a_j .
\]
Here the inner sum is at most the sum from $0$ to $j$, which
is bounded by $(j+1)M(T)^2\|x\|^2$. Write $s_L=\sum_{k\ge L}a_k$.
For any finitely supported scalar sequence $(c_k)_{k\ge0}$ with $|c_k|\le a_k$,
\[
 \left\|\sum_{k\ge L}c_kT^kx\right\|^2
 \le\left(\sum_{k\ge L}a_k\|T^kx\|\right)^2
 \le s_L\sum_{k\ge L}a_k\|T^kx\|^2
 \le\tfrac32 M(T)^2s_L^2\|x\|^2.
\]
Every finite tail thus has operator norm at most $\sqrt{3/2}\,M(T)s_L$.
Since $s_L\to0$, the Cauchy criterion gives norm convergence of
$\sum c_kT^k$ whenever $|c_k|\le a_k$, with the same tail bound.

Define $A$ by the series for $m=1$ and let $f_\ell$ be the Taylor
polynomial of $f$ through degree $\ell$. In $[z^k]f_\ell^m$ we keep
only the products of $m$ coefficients of $f$ whose indices sum to
$k$ and are each at most $\ell$. All products are nonnegative.
Thus $0\le a_k-[z^k]f_\ell^m\le a_k$, with equality to zero for
$k\le\ell$. The tail estimate gives
\[
 \left\|\sum_{k\ge0}a_kT^k-f_\ell(T)^m\right\|
 \le\sqrt{3/2}\,M(T)s_{\ell+1}\longrightarrow0 .
\]
Since $f_\ell(T)\to A$ in norm, the sum equals $A^m$.
Now $s_0=1$ gives the bound for $m\ge1$, and $M(T)\ge1$ covers
$m=0$. Subtracting the norm-convergent series for $m=1,2$
coefficientwise as in $2f-f^2=z$ gives $2A-A^2=T$.
\end{proof}
\section{Two copies in a finite nilpotent shift}\label{array}

It remains to construct $T$ with $M(T)\le\sqrt2+1/16$,
$1\in\sigma(T)$ and every nonzero vector cyclic over $\RR$.
Indeed, Lemma~\ref{square} then gives the required power bound,
and the identities $T=2A-A^2$ and $I-T=(I-A)^2$ transfer the
other two properties to $A$.

Why will we need two copies at each step? To show that a unit vector $\zeta$ cannot be orthogonal over
$\RR$ to the entire orbit of a unit vector $\xi$, we first
approximate both vectors at a finite stage. The next enlargement supplies a positive
lower bound $\mu_n$ for the real part of a suitable inner product
under the conditions of Lemma~\ref{pairtest}. This bound depends
on the new matrix. If we start again at a later stage, the
bound may decrease faster than the error of approximation.

Instead we keep that matrix and its $\mu_n$ fixed. At a later
stage we improve the approximation to $\xi$ and use the many
orthogonal copies of the fixed space. On each copy we rescale
both projected vectors to compensate for the number of copies.
Then the pairing on the whole space is an average of the
pairings on these rescaled vectors. If at least half the terms
are at least $\mu_n$ and we use the zero polynomial on the
remaining copies, this average is at least $\mu_n/2$.
Section~\ref{paths} gives the details. Each copy may require
a different polynomial, so we need a way to combine two
prescriptions and repeat the operation.

In Sections~\ref{array} and~\ref{tests}, cyclicity without a
field specified means cyclicity over $\CC$. Let $t$ be a cyclic
nilpotent operator on a $d$-dimensional complex Hilbert space
$\KK$, where $d\ge3$, and fix a unit cyclic vector $e$.
The ranges of consecutive powers strictly decrease until they
reach zero, since equality of two consecutive ranges would persist
under all later powers. Hence $t^d=0$. By cyclicity the $d$ vectors
$e,te,\ldots,t^{d-1}e$ span $\KK$ and thus form a basis. Let
$S_e:\CC^d\to\KK$ be the isomorphism
$S_e(\alpha)=\sum_{i=0}^{d-1}\alpha_i t^ie$.
\subsection*{Distinguishing the copies}
A polynomial in $t\oplus t$ acts in the same way on the two
copies. Suppose the short powers of a new operator $U$ imitate
the powers of $t$ on both, while one long power, divided by a
positive number $\lambda$, acts approximately as $\omega t$ on
one and $-\omega t$ on the other. Here $\omega=e^{\ii\pi/4}$.
What can we do with the difference in sign if our coefficients
must be real?

First leave out $t$. We seek a real polynomial $\rho$ with
$\rho(\omega)=1$, $\rho(-\omega)=0$ and $\rho(0)=0$. Its even
and odd parts must both take the value $1/2$ at $\omega$.
Since $\omega^4=-1$ and $\omega-\omega^3=\sqrt2$, we may take
\[
             \rho(w)=-w^4/2+(w-w^3)/(2\sqrt2).
\]
Now restore $t$. Let $J_\pm$ be isometries of $\KK$ into a
larger Hilbert space with mutually orthogonal ranges, let
$DJ_\pm=J_\pm t$ and put
$Y=\omega(J_+tJ_+^*-J_-tJ_-^*)$. The three terms of $\rho(Y)$
would involve three different powers of $t$. To put them all
at degree four, multiply $Y^a$ on the left by $D^{4-a}$.
Indeed, $D^{4-a}Y^aJ_\pm=(\pm\omega)^aJ_\pm t^4$ for
$1\le a\le4$, and $Y$ vanishes on the orthogonal
complement of the two copies. Thus
\[
       -\frac{Y^4}{2}+\frac{D^3Y-DY^3}{2\sqrt2}
                     =J_+t^4J_+^* .
\]
Changing the sign of $Y$ selects the minus copy. This gives
a nonzero example for $d\ge5$. The phases $\omega^2,\omega^4$
span $\CC$ over $\RR$, and so do $\omega,\omega^3$.
We shall use the even powers to prescribe the common part of
two complex coefficients and the odd powers to prescribe their
difference. Lemma~\ref{four} carries this out for polynomials
divisible by $z^4$.

We ask that $U^P/\lambda$ approximate $Y$ on the whole space
and that $U^k$ approximate $D^k$ for $0\le k\le d$. We call
these latter powers \emph{short}. Each error in the normalized
long power can occur in a product of up to four factors, with
a polynomial of degree at most $d$ on the left. The following tolerance allows
for these products, as calculated in Lemma~\ref{four}.
Given $0<\epsilon<1$, put
\[
 R=\max\{2,\max_{0\le k\le d}\|t^k\|\},\qquad B=R+1,\qquad
 \eta=\epsilon/(32B^4).
\]

\needspace{13\baselineskip}
\begin{proposition}\label{finite}
For each $\lambda\ge\eta^{-1}$ and every sufficiently large integer
$P>4d$ there exist a complex Hilbert space $E$ of dimension $2dP$,
isometries $J_-,J_+:\KK\to E$ with orthogonal ranges, a cyclic
nilpotent operator $U$ on $E$ with cyclic vector $J_-e$, and an
operator $D$ on $E$. For each $\sigma\in\{-,+\}$ we have
$DJ_\sigma=J_\sigma t$ and $J_\sigma\KK$ reduces $D$.
Set
\[
 E_c=J_-\KK\oplus J_+\KK,\qquad Z=J_+tJ_+^*-J_-tJ_-^* .
\]
There is a unit vector $b\in E$ such that
\begin{align}
 \|U^k-D^k\|&\le\eta,\quad
 \|(D|_{E_c^\perp})^k\|\le2 &&(0\le k\le d),\label{package}\\
 \|U^P-\omega\lambda Z\|&\le2,\qquad \|(U-I)b\|\le\epsilon,
       \label{longbound}\\
 M(U)&\le\max\{M(t),\sqrt2\}+\epsilon .\label{meanbound}
\end{align}
\end{proposition}

The three estimates have different uses. The short powers in
\eqref{package} preserve earlier polynomial actions up to a
controlled error (Lemma~\ref{transfer}). In \eqref{longbound}
the power $U^P$ distinguishes the copies (Lemma~\ref{four}),
while $b$ will give the spectral point $1$. It is
\eqref{meanbound} that allows the enlargement to be repeated
with summable increases in the bound for the initial means.

For the two polynomial arguments in Section~\ref{tests} one
can first read through the choice of $s_+$ after \eqref{chain}
and take the estimates of the proposition for granted. Their
proof and the simultaneous choices of $u$ and $P$ at its end
are needed for the construction in Section~\ref{limit}.

\begin{proof}
We use the coupled construction of Claude (Anthropic)
\cite{Anthropic} in the form
developed by Badea, Calderaro, Noor and Viana Reis
\cite[Sections~1--3, equation~(3.1)]{BCNR}. We use
Badea's phase \cite[Section~4.b]{B} in their recursion.
We also change the weights near the end of each row. A power which carries an input across a row boundary may be large. We must bound its contribution
to every initial quadratic mean.

\smallskip
\noindent\emph{The basis.}
Fix $\lambda\ge\eta^{-1}$ and for now take any integer $P>4d$.
If we arrange a basis in rows of length $P$ and send each vector
to its successor, $U^P$ moves down one row. On either copy we
want this move to apply $c_\sigma t$, with
$c_\pm=\pm\omega\lambda$. Starting at $t^ie$, after $j$ such
moves the desired old component is proportional to $t^{i+j}e$.
It vanishes as soon as $i+j\ge d$. This accounts for the
successively shorter initial parts of the rows.

Take $E$ with orthonormal basis $\phi_{r,i}$ for $0\le r<2d$
and $0\le i<P$.
Split the rows into two groups indexed by $\sigma\in\{-,+\}$,
starting at $r_-=0$ and $r_+=d$. In row $r=r_\sigma+j$ the
\emph{local row index} is $j$, where $0\le j<d$. Its two parts are
\[
 \begin{array}{ll}
 \text{\emph{head}} & 0\le i<d-j,\\
 \text{\emph{gap}}  & d-j\le i<P .
 \end{array}
\]
The same names denote the spans of the corresponding $\phi_{r,i}$.
Let $Q_H,Q_G$ project orthogonally onto the sums of all heads and
all gaps, respectively. Then $Q_Hx$ and $Q_Gx$ are the head and
gap components of $x\in E$.

Apply Gram--Schmidt to $e,te,\ldots,t^{d-1}e$. Let $J_\sigma$
send the resulting orthonormal basis, in order, to
$\phi_{r_\sigma,0},\ldots,\phi_{r_\sigma,d-1}$. The two copies
$J_\sigma\KK$ are exactly the two heads with $j=0$. Their sum
$E_c$ has orthogonal projection $P_c=\sum_{\sigma=\pm}J_\sigma J_\sigma^*$.

We leave the positive scales undetermined. In each group
write $s=s_\sigma$, $\Gamma=\Gamma_\sigma$, $c=c_\sigma$ and
let $\gamma_r$ be constant within the group. Fix $s_-=1$.
Let $w_i\ge1$ depend only on the column. To start the group we
use $h_{r_\sigma,i}=sJ_\sigma t^ie$ for $i<d$. In the next row
we would like $h_{r_\sigma+1,i}=c h_{r_\sigma,i+1}$ for $i+1<d$.
That would make the vectors dependent. Adding a new coordinate
of size $\Gamma$ will restore independence. Repeating this
operation gives, in order of increasing row,
\begin{equation}\label{basis}
 h_{r,i}=
 \begin{cases}
 sJ_\sigma t^ie & j=0,\ i<d,\\
 c h_{r-1,i+1}+\Gamma\phi_{r,i} & j>0,\ i+j<d,\\
 \gamma_r w_i\phi_{r,i} & i+j\ge d .
 \end{cases}
\end{equation}
Each recursion step decreases $j$ by one and increases $i$ by one.
For $i+j<d$, substitution down to row $r_\sigma$ gives
\[
 h_{r,i}=s c^jJ_\sigma t^{i+j}e+
          \Gamma\sum_{a=0}^{j-1}c^a\phi_{r-a,i+a}.
\]
The sum is empty for $j=0$. The terms lie in heads in distinct
rows, so $h_{r,i}$ may have components in several heads. The change
of basis is triangular by rows. Each copy block $sJ_\sigma S_e$
maps $\CC^d$ isomorphically onto its head. The remaining diagonal
entries $\Gamma$ and $\gamma_r w_i$ are positive. Thus the
$h_{r,i}$ form a basis of $E$.

In this \emph{chain basis}, ordered by $rP+i$, let $U$ send each vector
to its successor and the last to zero. Then $U$ is nilpotent with
cyclic vector $h_{0,0}=J_-e$.

\needspace{14\baselineskip}
To see which part of a chain vector moves from one row to
the next, take $d=3$ and fix a group. Write $r=r_\sigma+j$.
The entries below are the projections $J_\sigma^*h_{r,i}/s$
back onto $\KK$, as given by the expansion of \eqref{basis}.
\[
 \begin{array}{c|cccc}
        & i=0&i=1&i=2&3\le i<P\\ \hline
   j=0  & e&te&t^2e&0\\
   j=1  & cte&ct^2e&0&0\\
   j=2  & c^2t^2e&0&0&0
 \end{array}
\]
Moving one place to the right in a row applies $t$ to the
entry. Moving down one row within the group applies $ct$.
A zero in the table indicates a gap position. The chain vector there
is nonzero, so the shift continues after its projection has
vanished.

Define $D$ on $J_\sigma\KK$ by $DJ_\sigma=J_\sigma t$. On each other head
let $D\phi_{r,i}=\phi_{r,i+1}$, and on each gap let
$D\phi_{r,i}=(w_{i+1}/w_i)\phi_{r,i+1}$, except that $D$ sends
the last vector of each of these parts to zero. These actions
form an orthogonal direct sum.

\smallskip
\noindent\emph{Coordinates and powers.}
For integers $r,a\ge0$, write $a=qP+i$ with $0\le i<P$ and
set $[a]=i$. Write $h_{r,a}=h_{r+q,i}$ if $r+q<2d$, and
$h_{r,a}=0$ otherwise. Thus $U^k h_{r,i}=h_{r,i+k}$ for $k\ge0$.
The moving index $rP+i+k$ crosses a row end at each multiple
of $P$ it reaches after the start. It survives while it is less
than $2dP$, visiting the position in row $r+\lfloor(i+k)/P\rfloor$
and column $[i+k]$.

We estimate powers on the following \emph{input basis}. At a copy
position $(r_\sigma,i)$ with $i<d$ the input is $J_\sigma t^ie$.
At every other position it is $\phi_{r,i}$. We call an input a
\emph{head input} or a \emph{gap input} according to its position.
On a copy, $i$ labels the iterate $t^ie$. Its image $J_\sigma t^ie$
can have several nonzero orthonormal coordinates.
For example, on a head with $j>0$,
$\Gamma\phi_{r,i}=h_{r,i}-c h_{r-1,i+1}$. Applying $U^k$ to
this identity and the two scalar multiples in \eqref{basis} gives
\begin{equation}\label{chain}
\begin{aligned}
 U^kJ_\sigma t^ie&=s^{-1}h_{r_\sigma,i+k} &&(i<d),\\
 U^k\phi_{r,i}&=\Gamma^{-1}(h_{r,i+k}-c h_{r-1,i+1+k})
                 &&(j>0,\ i+j<d),\\
 U^k\phi_{r,i}&=(\gamma_r w_i)^{-1}h_{r,i+k} &&(i+j\ge d).
\end{aligned}
\end{equation}
The factors outside the $h$'s use the parameters of the input
row. Each surviving $h$ uses the parameters of its destination
in \eqref{basis}.

\smallskip
\noindent\emph{The relative sizes of the coordinates.}
For $i+1<d$ we obtain from \eqref{chain}
\[
 U^PJ_\sigma t^ie=cJ_\sigma t^{i+1}e+
                  (\Gamma/s)\phi_{r_\sigma+1,i}.
\]
Thus we want $\Gamma/s$ small. What happens to the coordinate
which we added to secure independence? In the interior, for
$j>0$ and $i+j+1<d$,
\[
 \Gamma U\phi_{r,i}=h_{r,i+1}-c h_{r-1,i+2}
                     =\Gamma\phi_{r,i+1}.
\]
Still with $j>0$, at $i+j+1=d$ the two destinations are in gaps. The same
difference now gives
\[
 U\phi_{r,i}=\frac{\gamma_r}{\Gamma}
       (w_{i+1}\phi_{r,i+1}-c w_{i+2}\phi_{r-1,i+2}),
\]
since the two rows belong to the same group. We want
$\gamma_r/\Gamma$ small as well and shall keep the weights
in these first columns bounded. Take both ratios equal to
$u$, where $0<u<1$. Thus $\Gamma=us$ and $\gamma_r=u^2s$.

It remains to decide the relative sizes of the two copies.
At time $P$, row $d-1$ moves to row $d$. For the head input
at column zero the coefficient of $J_+e$ in \eqref{chain} is
$s_+/\Gamma_-=s_+/u$. For the gap inputs $1\le i<d$ the
coefficient of $J_+t^ie$ is $s_+/(\gamma_{d-1}w_i)=s_+/(u^2w_i)$.
Asking that both coefficients be at most $u$, using only
$w_i\ge1$, gives $s_+\le u^2$ and $s_+\le u^3$, respectively.
We take the largest size guaranteed by both, namely
\[
 s_-=1,\quad s_+=u^3,\quad
 \Gamma_\sigma=us_\sigma,\quad \gamma_r=u^2s_\sigma
 \quad(r_\sigma\le r<r_\sigma+d).
\]

\smallskip
\noindent\phantomsection\label{spike}\emph{One step before the row change.}
At $k=P-1$, for $\phi_{r,0}$ with $j>0$, the middle line of
\eqref{chain} gives
\[
 \Gamma U^{P-1}\phi_{r,0}=h_{r,P-1}-c h_{r-1,P}
                         =h_{r,P-1}-c h_{r,0}.
\]
The first term is in a gap. Only the second index has crossed a row
end, so the head component of the output is $-c h_{r,0}/\Gamma$. At $j=d-1$ the projection
of that component onto the copy is
$-s c^d J_\sigma t^{d-1}e/\Gamma$, of norm
$\lambda^d\|t^{d-1}e\|/u$. Since $t^{d-1}e\ne0$, this grows
without bound as $u$ decreases for fixed $\lambda$. In particular
we cannot estimate the initial means by bounding every power
in the same way as $U^P$. We shall count how often an input can
visit a head.

\smallskip
\noindent\emph{Choosing the weights in the gaps.}
For a gap input the denominator in \eqref{chain} contains $w_i$.
If one of the short powers carries this input to the next row,
then $i\ge P-d$. We want the weights there to grow with $P$.
But as long as we stay in the gap, the same formula gives
the ratio $w_{i+k}/w_i$. Its square must have bounded averages
even if we stop before the end of the row.

Measure the distance $P-i$ to the next row, adding $d$ so that
a change of at most $d$ columns within a row changes this
quantity by a factor of at most two. Normalizing at zero, try
\[
 w_i=\left(\frac{P+d}{P-i+d}\right)^\alpha
 \qquad(0\le i<P).
\]
Then $w_{P-d}=((P+d)/(2d))^\alpha$ grows for fixed $d$ exactly
when $\alpha>0$. To obtain the constant $\sqrt2$ in
\eqref{meanbound} we ask for a bound of two on the averages
of the squared ratios.

Put $L=P-i$, $\beta=2\alpha$ and $1\le m\le L$. For $0<\beta<1$,
\[
\begin{aligned}
 \frac1m\sum_{k=0}^{m-1}\frac{w_{i+k}^2}{w_i^2}
 &=\frac1m\sum_{v=L-m+1}^{L}
                  \left(\frac{L+d}{v+d}\right)^\beta
 \le\frac{L^\beta}{m}\int_{L-m}^{L}y^{-\beta}\,dy\\
 &=\frac{1-(1-m/L)^{1-\beta}}{(1-\beta)m/L}
 \le\frac1{1-\beta}.
\end{aligned}
\]
Indeed $(L+d)/(v+d)\le L/v$ and
$v^{-\beta}\le\int_{v-1}^{v}y^{-\beta}\,dy$.
The last inequality uses $x^{1-\beta}\ge x$ on $[0,1]$.

Could we make the weights grow faster and still keep the bound
two? Start at $i=d$ in the first gap and take $m=L=P-d$.
For $0<\beta<1$, integrate the decreasing function
$(y+d)^{-\beta}$ over $[v,v+1]$ for each $1\le v\le L$.
The same average is bounded below by
\[
 \frac{(L+d)^\beta}{L}\int_1^{L+1}(y+d)^{-\beta}\,dy
 =\frac{(L+d)^\beta}{L}
   \frac{(L+1+d)^{1-\beta}-(1+d)^{1-\beta}}{1-\beta}
 \longrightarrow\frac1{1-\beta}
\]
as $P\to\infty$ with $d$ fixed. For $\beta=1$ the average is
$(L+d)L^{-1}\sum_{v=1}^{L}(v+d)^{-1}$, which tends to infinity.
Each ratio in the sum is nondecreasing in $\beta$. Hence within
this family the largest exponent $\alpha$ giving the bound two
for all these averages is $1/4$. We use $\alpha=1/4$ from now on.
This fourth root comes from the quadratic means. The fourth root
in Section~\ref{short} came from the phase and the recovery of $S$.

\smallskip
\noindent\emph{Bounds independent of the row length.}
For $x\in E$ set
$\alpha_\sigma=(\alpha_{\sigma,i})_{i=0}^{d-1}=S_e^{-1}J_\sigma^*x$
and $x_{r,i}=\ip{x}{\phi_{r,i}}$. In the input basis,
\[
 x=\sum_{\sigma=\pm}\sum_{i=0}^{d-1}\alpha_{\sigma,i}J_\sigma t^ie+
       \sum_{(r,i)\,\mathrm{outside}\ E_c}x_{r,i}\phi_{r,i},
\]
where the second sum runs over all positions outside the two
copy heads. Since $\sum_\sigma\|J_\sigma^*x\|^2=\|P_cx\|^2$,
\[
 \sum_\sigma\|\alpha_\sigma\|^2+\|(I-P_c)x\|^2
 \le\max(1,\|S_e^{-1}\|^2)\|x\|^2.
\]
There are $h=2\sum_{j=0}^{d-1}(d-j)=d(d+1)$ head positions.
By Cauchy--Schwarz the sum of the absolute values of all head
coefficients and any $d$ or fewer gap coefficients is bounded by
$C_e\|x\|$, where
\[
                   C_e=\sqrt{h+d}\max(1,\|S_e^{-1}\|).
\]
For $i+j<d$ the expansion by distinct rows gives
\[
 \|h_{r,i}\|^2=s^2\lambda^{2j}\|t^{i+j}e\|^2+
                 \Gamma^2\sum_{a=0}^{j-1}\lambda^{2a}.
\]
The sum is empty for $j=0$. Consequently the constant
\[
 K_u=(1+\lambda)u^{-5}\max_{r,i\ \mathrm{in\ heads}}\|h_{r,i}\|
\]
is independent of $P$. Since $s,\Gamma,\gamma_r\ge u^5$, the
head component of a single output in \eqref{chain} has norm at
most $K_u$ for a head input and at most $K_u/w_i$ for a gap input.

\smallskip
\noindent\emph{Short powers.}
The successive weights of a gap shift telescope. For $0\le k\le d$
each surviving shift satisfies
\[
      (w_{i+k}/w_i)^4=1+\frac{k}{P-i-k+d}
                   \le 1+\frac{d}{d+1}.
\]
Hence $\|(D|_{E_c^\perp})^k\|\le2$ and $\|D^k\|\le R$ in this range.
For the head inputs, the starting columns in \eqref{chain} are at
most $d-1$, so neither subscript crosses a row end. We have
$w_{2d}^4=(P+d)/(P-d)<5/3$ since $P>4d$. On a copy the output
equals $J_\sigma t^{i+k}e$ if $i+k<d$. Otherwise $t^{i+k}=0$
and the output is $u^2w_{i+k}\phi_{r_\sigma,i+k}$ of norm at most
$2u^2$. For a head with $j>0$, the two destination positions
in \eqref{chain} have the same sum of column and local row indices,
namely $i+j+k$. If this is less than $d$, \eqref{basis} gives
$h_{r,i+k}-c h_{r-1,i+1+k}=\Gamma\phi_{r,i+k}$, as required
by $D^k$. Otherwise $D^k\phi_{r,i}=0$ and $\gamma_r=\gamma_{r-1}=u\Gamma$
gives
\[
 U^k\phi_{r,i}
   =u\big(w_{i+k}\phi_{r,i+k}-c w_{i+1+k}\phi_{r-1,i+1+k}\big).
\]
Its norm is at most $2(1+\lambda)u$.

For a gap input with $i+k<P$ the last line of \eqref{chain}
gives $(w_{i+k}/w_i)\phi_{r,i+k}$, exactly the action of $D^k$.
Otherwise $D^k$ kills the input. A surviving output has column
$i+k-P<d$. For a gap destination the factor is
$\gamma_{r+1}w_{i+k-P}/(\gamma_r w_i)\le2/w_i$ because the
$\gamma_r$ do not increase. For a head destination the bound
is $K_u/w_i$. At most $2dk\le2d^2$ gap inputs cross, all with
$w_i\ge w_{P-d}$. Their absolute coefficients sum to at most
$\sqrt2\,d\|x\|$ by orthonormality. Using $C_e\|x\|$ for the
head inputs proves
\begin{equation}\label{small}
 \|U^k-D^k\|
 \le 2C_e(1+\lambda)u+\frac{\sqrt2\,d\max(K_u,2)}{w_{P-d}}
 \qquad(0\le k\le d).
\end{equation}

\smallskip
\noindent\emph{An approximate eigenvector at $1$.}
On a long interval of the first gap, away from the right end,
the consecutive weights have ratios close to one. The sum of
the coordinate vectors on such an interval changes under the
unweighted shift only at its endpoints. Put
$a=\lceil P/4\rceil$, $a'=\lfloor P/2\rfloor$,
$\ell=a'-a+1$ and $b=\ell^{-1/2}\sum_{i=a}^{a'}\phi_{0,i}$.
These positions and their successors lie in the first gap, and
$\|b\|=1$. For $a\le i\le a'$ concavity of the fourth root gives
\[
 0\le w_{i+1}/w_i-1\le\frac{1}{4(P-i-1+d)}\le\frac{1}{2P}.
\]
In the identity
\[
 (U-I)b=\frac{\phi_{0,a'+1}-\phi_{0,a}}{\sqrt\ell}
    +\frac1{\sqrt\ell}\sum_{i=a}^{a'}(w_{i+1}/w_i-1)\phi_{0,i+1},
\]
the two endpoint vectors are orthogonal, and so are the vectors
within the sum. Hence $\|(U-I)b\|\le\sqrt{2/\ell}+1/(2P)$.

\smallskip
\noindent\emph{The power at one row length.}
At $k=P$ the first line of \eqref{chain} sends $J_\sigma t^ie$,
for $i<d-1$, to
\[
       c_\sigma J_\sigma t^{i+1}e+u\phi_{r_\sigma+1,i}.
\]
The first term is precisely the prescribed action of $\omega\lambda Z$.
For $i=d-1$ the copy action vanishes since $t^d=0$, and the
destination is a gap. The output is
$u^2 w_{d-1}\phi_{r_\sigma+1,d-1}$, of norm at most $2u^2$.

On another head ($j>0$) the output is
$\Gamma^{-1}(h_{r+1,i}-c h_{r,i+1})$.
If $i+j+1<d$, the recursion cancels the second term, leaving
$\phi_{r+1,i}$. If $i+j+1=d$ and $j\le d-2$, both terms are in
gaps, giving
\[
 u(w_i\phi_{r+1,i}-c w_{i+1}\phi_{r,i+1}).
\]
There remains $j=d-1$, when $i=0$. In the first group the next
row starts a copy and $s_+/\Gamma=u^3/u=u^2$. In the second group
the next row is past the end of the chain. Thus
\[
 \begin{aligned}
 U^P\phi_{d-1,0}&=u^2J_+e-c_-u w_1\phi_{d-1,1},\\
 U^P\phi_{2d-1,0}&=-c_+u w_1\phi_{2d-1,1}.
 \end{aligned}
\]

A gap input in the last row is killed. For a surviving gap-to-gap
shift the coefficient is $\gamma_{r+1}/\gamma_r\le1$ because
the column is unchanged. A gap can enter a head only when the
local row index returns to zero, from row $d-1$ at $1\le i<d$.
The images of these $d-1$ inputs are
\[
     \frac{s_+J_+t^ie}{\gamma_{d-1}w_i}
           =\frac{u}{w_i}J_+t^ie ,
\]
of norm at most $u\|S_e\|$. Let $W$ agree with the exact shifts
$\phi_{r,i}\mapsto\phi_{r+1,i}$ on $j>0$, $i+j+1<d$, and with the
surviving gap-to-gap shifts above. Set $W=0$ on all other coordinate
vectors. The nonzero columns have distinct orthogonal destinations
and lengths at most one, so $\|W\|\le1$. The difference
$U^P-\omega\lambda Z-W$ vanishes except on the heads and the
$d-1$ gap inputs just found. In the input basis of \eqref{chain}
each remaining column has norm at most $2(1+\lambda)(1+\|S_e\|)u$
by the formulas above. The bound for the sum of the absolute
coefficients yields
\begin{equation}\label{row}
 \|U^P-\omega\lambda Z\|
       \le1+2C_e(1+\lambda)(1+\|S_e\|)u .
\end{equation}

\smallskip
\noindent\emph{Initial averages.}
We have already bounded the sum of the squared ratios by $2m$
for any $m$ steps up to the end of a row, starting in any
column $i$. To allow a change of row, put $L=P-i$.
If $N>L$, write $N=L+qP+a$ with $0\le a<P$. Each new row
starts at column zero. Applying the estimate there with
$w_0=1$ bounds the sum by $2L+(2qP+2a)/w_i^2\le2N$.
Together with the case $N\le L$, this gives
\begin{equation}\label{weight}
             \sum_{k=0}^{N-1}w_{[i+k]}^2/w_i^2\le2N
                         \qquad(N\ge1).
\end{equation}

For $N\ge1$ define
\[
 \mathcal M_N(F)=\sup_{\|x\|=1}
 \left(\frac1N\sum_{k=0}^{N-1}\|F_kx\|^2\right)^{1/2}
\]
for a sequence $F=(F_k)_{k\ge0}$ of operators on $E$.
This is the norm of the map $x\mapsto N^{-1/2}(F_kx)_{0\le k<N}$
into the Hilbert sum $E^N$. On the gaps we have an estimate
for $U$ itself when the output is also in a gap. On the heads
we have the old estimate for $D$. Their orthogonal sum will
give a maximum, so the estimate can be iterated without adding
$\sqrt2$ at each step. This leaves three errors in
\[
 \begin{aligned}
 U^k={}&Q_G U^k Q_G+Q_H D^k Q_H\\
       &+Q_H(U^k-D^k)Q_H+Q_G U^k Q_H+Q_H U^k Q_G .
 \end{aligned}
\]
For fixed $k$ the map $rP+i\mapsto rP+i+k$ is injective on the
surviving chain positions. A gap input landing in a gap in row
$r'$ contributes the scalar $\gamma_{r'} w_{[i+k]}/(\gamma_r w_i)$.
Since $r'\ge r$, its modulus is at most $w_{[i+k]}/w_i$. The
destinations are orthogonal. Thus \eqref{weight} gives
\[
 \frac1N\sum_{k<N}\|Q_GU^kQ_Gx\|^2
 \le\sum_{(r,i)\,\mathrm{in\ gaps}}|x_{r,i}|^2
          \frac1N\sum_{k<N}\frac{w_{[i+k]}^2}{w_i^2}
 \le 2\|Q_Gx\|^2.
\]
On the heads $D$ is a direct sum of two copies of $t$ and
contractions. Since $M(t)\ge1$, its corresponding squared mean
is at most $M(t)^2\|Q_Hx\|^2$. The two outputs are orthogonal
for each $k$, so their sum has squared mean bounded by
\[
 2\|Q_Gx\|^2+M(t)^2\|Q_Hx\|^2
 \le\max\{2,M(t)^2\}\|x\|^2 .
\]
For the other three terms we use the triangle inequality in $E^N$.

\smallskip
\noindent\emph{Head inputs with head outputs.}
Before either index in the middle line of \eqref{chain} crosses a
row end, the recursion gives the prescribed shift on heads or both
indices have entered gaps. On the copies, the head component
also agrees with $D^k$ before the first crossing. Consequently
$Q_H(U^k-D^k)Q_H$ vanishes for $k<P-d$, since each starting
column is at most $d-1$. Its contribution is zero when $N\le P-d$.
For $k\ge P-d>d$, $D^k$ vanishes on heads. Each fixed head
input in \eqref{chain} has at most two moving indices. Each
increases by one at each step until it leaves the chain, so it
visits at most $h$ head positions. For such an input $y$ and
$N>P-d$ this gives
\[
 \frac1N\sum_{k<N}\|Q_H(U^k-D^k)y\|^2\le\frac{2hK_u^2}{N}.
\]
The sum of the absolute head coefficients is at most $C_e\|x\|$.
Adding these column estimates in $E^N$ after taking square roots gives
\[
       \mathcal M_N\big((Q_H(U^k-D^k)Q_H)_k\big)
                    \le C_e K_u\sqrt{2h/(P-d)}.
\]

\smallskip
\noindent\emph{Head inputs with gap outputs.}
For a copy input, a surviving gap term of row $r'$ has
$\gamma_{r'}/s\le u^2$, so its norm is at most $u^2w_{[i+k]}$.
For another head input the two moving indices start in rows
$r,r-1$ of the same group. The initial factors satisfy
$\gamma_r=\gamma_{r-1}=u\Gamma$, and the $\gamma$'s can only
decrease along the chain.
Thus the gap component has norm at most
$u(w_{[i+k]}+\lambda w_{[i+1+k]})$. For each starting column $a$
used here, $a\le d-1$, and \eqref{weight} yields
\[
 \left(\frac1N\sum_{k<N}w_{[a+k]}^2\right)^{1/2}
             \le\sqrt2\, w_a\le2\sqrt2 .
\]
As $u^2\le u$, the bound per input in the normalized Hilbert sum
is at most $2\sqrt2(1+\lambda)u$. The coefficient estimate gives
\[
      \mathcal M_N\big((Q_GU^kQ_H)_k\big)
               \le 2\sqrt2\,C_e(1+\lambda)u .
\]

\smallskip
\noindent\emph{Gap inputs with head outputs.}
A gap input close to the end of its row can reach a head even
when $N$ is small. In this case $w_i$ is large. For earlier
columns it is the length $N$ of the average which must be large.
We need a lower bound for $\sqrt N\,w_i$ covering both cases.
Let $A_k$ consist of the gap positions $(r,i)$ for which
$rP+i+k$ is a head position in the chain. For fixed $k$ there
are at most $h$ such inputs by injectivity. The resulting head
vectors need not be orthogonal. Cauchy--Schwarz gives
\[
 \|Q_HU^k Q_Gx\|^2
 \le\left(\sum_{(r,i)\in A_k}|x_{r,i}|K_u/w_i\right)^2
 \le h K_u^2\sum_{(r,i)\in A_k}|x_{r,i}|^2/w_i^2 .
\]
For a fixed input, the increasing index $rP+i+k$ visits each
head position at most once, so this input occurs for at most $h$ values
of $k$. It can contribute for $k<N$ only after a row change,
so $P-i\le k<N$. In that case
\[
 \left(\frac{\sqrt N w_i}{w_{P-1}}\right)^4
    =\frac{N^2(d+1)}{P-i+d}\ge1,
\]
because $P-i+d\le N+d\le N^2(d+1)$. Summing over $k$ and then
using the bound on the number of visits gives
\[
 \frac1N\sum_{k<N}\|Q_HU^k Q_Gx\|^2
 \le h^2K_u^2\!\!\sum_{\substack{(r,i)\ \text{in gaps}\\P-i\le N}}
      \frac{|x_{r,i}|^2}{Nw_i^2}
 \le\frac{h^2K_u^2}{w_{P-1}^2}\|x\|^2 .
\]
These estimates hold for every $N$, including $N<P$. Taking
the supremum over $N$ in the decomposition gives
\[
 \begin{aligned}
 M(U)\le{}&\max\{\sqrt2,M(t)\}+C_eK_u\sqrt{2h/(P-d)}\\
           &+2\sqrt2\,C_e(1+\lambda)u+hK_u/w_{P-1}.
 \end{aligned}
\]

\smallskip
\noindent\emph{Simultaneous choices.}
Fixing $t,e,\epsilon,\lambda$ has fixed $C_e,h,R,B,\eta$.
Take $u=2^{-q}$ for the first integer $q\ge1$ for which
\[
 \begin{aligned}
 2C_e(1+\lambda)u &\le\eta/2,\\
 2C_e(1+\lambda)(1+\|S_e\|)u &\le1,\\
 2\sqrt2\,C_e(1+\lambda)u &\le\epsilon/3.
 \end{aligned}
\]
Such a $q$ exists since the three left sides tend to zero with $u$.
Now $K_u$ is fixed. Since
$w_{P-d}^4=(P+d)/(2d)$ and $w_{P-1}^4=(P+d)/(d+1)$,
every sufficiently large $P>4d$ satisfies
\[
 \frac{\sqrt2\,d\max(K_u,2)}{w_{P-d}}\le\frac\eta2,\qquad
 C_eK_u\sqrt{\frac{2h}{P-d}}\le\frac\epsilon3,\qquad
 \frac{hK_u}{w_{P-1}}\le\frac\epsilon3 .
\]
Also $\ell=\lfloor P/2\rfloor-\lceil P/4\rceil+1\ge P/4-1$,
so $\sqrt{2/\ell}+1/(2P)\le\epsilon$ for all sufficiently large $P$.
For any such common choice, \eqref{small} is at most $\eta/2+\eta/2$
and \eqref{row} is at most $1+1$. The three errors in the estimate
of $M(U)$ are each at most $\epsilon/3$, proving \eqref{meanbound}.
The choices are independent of $N$.
\end{proof}

\section{One real polynomial on two copies}\label{tests}

There are two distinct uses of the copies. At one stage we
want a polynomial whose value on a vector has a positive real
pairing with a second vector. For this we shall allow complex
coefficients. At the next stage we have two orthogonal copies of the old space.
There we must approximate two independently chosen complex
actions by a single real polynomial. We will repeat the second
operation, so the output polynomial must satisfy the same
degree and coefficient restrictions as the inputs, relative to
the new dimension.

For $p(z)=\sum_{k\ge0}a_kz^k\in\CC[z]$, write
$|p|_1=\sum_{k\ge0}|a_k|$. In dimension $a\ge1$ a
\emph{test polynomial} is a polynomial $p\in z^4\CC[z]$ with
$\deg p<a$ and $|p|_1\le1$. We take $\deg 0=-\infty$, so zero
is allowed. A \emph{real test polynomial} also has all its
coefficients in $\RR$.
The coefficient bound controls errors when we
replace the short powers of one operator by those of another.
The factor $z^4$ allows us to bring the four powers to the
same degree as in Section~\ref{array}. We require no bound
on $\|p(t)\|$ in the definition. The next lemma supplies one
for the particular tests used to start the iteration.

\needspace{12\baselineskip}
\begin{lemma}\label{pairtest}
For each fixed chain \eqref{basis}--\eqref{chain} in the proof
of Proposition~\ref{finite} there is a number $\mu>0$ with the
following property. For any $v,w\in E$
satisfying
\begin{equation}\label{pairs}
 \|v\|,\|w\|\le2,\qquad
 \|\sqrt2 J_-^*v\|,\|\sqrt2 J_+^*w\|\ge1/2,
\end{equation}
there is a test polynomial $p$ in dimension $2dP$ such that
\[
                 \|p(U)\|\le1,\qquad \Re\ip{p(U)v}{w}\ge\mu.
\]
\end{lemma}

\begin{proof}
We use the chain argument of \cite[Proposition~3.1(e)]{BCNR}.
Let $a_0$ be the least $rP+i$ at which the coefficient of
$h_{r,i}$ in $v$ is nonzero. Every chain vector of index greater
than $(d-1)P$ is orthogonal to the first copy. Indeed, in row
$d-1$ only column zero belongs to the head, and the recursion restarts
at row $d$. Since $J_-^*v\ne0$, we have $a_0\le(d-1)P$.

Write $H_{rP+i}=h_{r,i}$ for $0\le r<2d$, $0\le i<P$. Put $\ell=2dP-1$ and
$v=\sum_{a=a_0}^\ell\alpha_aH_a$ with $\alpha_{a_0}\ne0$.
For $P\le k\le \ell-a_0$ we have
\[
 U^kv=\alpha_{a_0}H_{a_0+k}
             +\sum_{a=a_0+1}^{\ell-k}\alpha_aH_{a+k}.
\]
At $k=\ell-a_0$ the sum is empty, giving $H_\ell$ in the complex
span of these iterates. Decreasing $k$ by one at a time, all the
vectors in the sum have already been obtained. Subtraction and
division by $\alpha_{a_0}$ give $H_{a_0+k}$. Since $a_0+P\le dP$,
this span contains $H_{dP+i}=u^3J_+t^ie$ for $0\le i<d$,
hence the whole second copy. If all these iterates were orthogonal
to $w$, then $J_+^*w=0$, contrary to \eqref{pairs}. It follows that
\[
 \mu=\min_{\text{pairs in }\eqref{pairs}}\,
       \max_{P\le k<2dP}
          \frac{|\ip{U^kv}{w}|}{\max(1,\|U^k\|)}>0 .
\]
Indeed the pairs form a closed bounded set in the finite-dimensional
space $E\times E$ and include $(J_-e,J_+e)$. The finite maximum
is continuous and is positive at every such pair, so its attained
minimum is positive. For a maximizing $k$ let
$\beta=\ip{U^kv}{w}\ne0$ and $c_k=\max(1,\|U^k\|)$. With
\[
 p(z)=\frac{\overline\beta}{|\beta|}\frac{z^k}{c_k}
 \quad\text{we have}\quad
 \ip{p(U)v}{w}=\frac{|\beta|}{c_k}\ge\mu.
\]
Here the inner product is linear in the first variable.
Furthermore $\|p(U)\|\le1$, $|p|_1=1/c_k\le1$ and
$4\le P\le k<2dP$. Thus $p$ is a test polynomial.
\end{proof}

We now adapt the complex separation argument of
\cite[Proposition~3.1(d)]{BCNR}. The calculation with $t^4$
in Section~\ref{array} selected just one copy. We need arbitrary
complex coefficients on both copies, with an error bound on
the whole enlarged space.

\begin{lemma}\label{four}
For the operators in Proposition~\ref{finite}, let $p_-,p_+$ be
test polynomials in dimension $d$. There is a real test polynomial
$g$ in dimension $2dP$ such that
\[
 \left\|g(U)-\sum_{\sigma=\pm}J_\sigma p_\sigma(t)J_\sigma^*\right\|
 \le3\epsilon/4 .
\]
The estimate is in operator norm on $E$.
\end{lemma}
\begin{proof}
For $d=3,4$ both polynomials vanish and we take $g=0$.
Otherwise write $p_\pm=z^4q_\pm$. To find real polynomials
$b_a$ with $\sum_{a=1}^4(\pm\omega)^a b_a=q_\pm$, write the
left side as
\[
           (-b_4+\ii b_2)\ \pm\ \omega(b_1+\ii b_3).
\]
Adding and subtracting the two equations gives the required
values of the two parentheses,
\[
             F=\frac{q_++q_-}{2},\qquad
             G=\frac{q_+-q_-}{2\omega},
\]
respectively. Taking real and imaginary parts coefficientwise gives
\[
          (b_1,b_2,b_3,b_4)=(\Re G,\Im F,\Im G,-\Re F).
\]
Since $|\omega|=1$ we have
$|F|_1,|G|_1\le(|q_+|_1+|q_-|_1)/2\le1$.
Taking real or imaginary parts cannot increase the modulus of
any coefficient, so $|b_a|_1\le1$.
Thus $\sum_{a=1}^4(\pm\omega)^a b_a=q_\pm$ with all four
coefficient norms under control.
For $1\le a\le4$ set $Q_a(z)=z^{4-a}b_a(z)$, and put
\[
                 g(z)=\sum_{a=1}^4\lambda^{-a}z^{aP} Q_a(z).
\]
The factor $z^{4-a}$ supplies the missing powers of $t$ when
the $a$th power of $\omega Z$ acts on a copy.
Since $\deg q_\pm\le d-5$, we have $\deg Q_a\le d-1-a$.
All coefficients of $g$ are real and every summand is divisible
by $z^P$, hence by $z^4$. Since $\lambda\ge\eta^{-1}>2$,
\[
 \begin{aligned}
 \deg g&\le\max_{1\le a\le4}(aP+d-1-a)=4P+d-5<2dP,\\
 |g|_1&\le\sum_{a=1}^4\lambda^{-a}|Q_a|_1
       \le\sum_{a\ge1}\lambda^{-a}=\frac1{\lambda-1}<1 .
 \end{aligned}
\]

Put $X=U^P/\lambda$ and $Y=\omega Z$. By \eqref{longbound},
$\|X-Y\|\le2/\lambda$. Since $\|Z\|=\|t\|\le R$ and
$\lambda\ge\eta^{-1}>2$, we have $\|X\|,\|Y\|\le B$.
Expanding $X^a-Y^a$ as $\sum_{\ell=0}^{a-1}X^{a-1-\ell}(X-Y)Y^\ell$
gives $\|X^a-Y^a\|\le2a B^{a-1}/\lambda$.
By \eqref{package}, $\|D^k\|\le R$ for $0\le k\le d$, since the
copies carry $t^k$. As $|Q_a|_1\le1$ and $\deg Q_a\le d$,
we get $\|Q_a(D)\|\le R$ and $\|Q_a(U)-Q_a(D)\|\le\eta$. Subtracting the two products in the order
\[
 Q_a(U)X^a-Q_a(D)Y^a
   =(Q_a(U)-Q_a(D))X^a+Q_a(D)(X^a-Y^a)
\]
gives, since $g(U)=\sum_{a=1}^4 Q_a(U)X^a$,
\[
 \begin{aligned}
 \left\|g(U)-\sum_{a=1}^4 Q_a(D)Y^a\right\|
 &\le\sum_{a=1}^4(\eta B^a+2aR B^{a-1}/\lambda)\\
 &\le\eta B^4\sum_{a=1}^4(1+2a)=24\eta B^4=3\epsilon/4 .
 \end{aligned}
\]
Here $1/\lambda\le\eta$, $R\le B$ and $B\ge1$.
Every $Y^a$ in this sum annihilates $E_c^\perp$. On a copy,
$YJ_\pm=\pm\omega J_\pm t$ and $DJ_\pm=J_\pm t$, whence
\[
 \sum_{a=1}^4Q_a(D)Y^aJ_\pm
 =J_\pm\sum_{a=1}^4(\pm\omega)^a t^{4-a}b_a(t)t^a
 =J_\pm t^4 q_\pm(t)=J_\pm p_\pm(t).
\]
This identifies the comparison operator on all three summands
of $E=J_-\KK\oplus J_+\KK\oplus E_c^\perp$.
\end{proof}

\section{The limit and the later polynomial errors}\label{limit}

Suppose the pairing in Lemma~\ref{pairtest} has lower bound
$\mu_n$ at level $n$. We shall keep at least half this bound
when we average over copies. Two operator errors remain. First we must
combine the tests on these copies up to a level $N>n$. Then
we must pass the resulting polynomial from level $N$ to the
limit. The first error uses the steps from $n+1$ to $N$, the
second those after $N$. Thus it is the sum of the tolerances
after level $n$ that we want small compared with $\mu_n$,
however large $N$ may have to be.

Start with $\KK_0=\CC^3$, $d_0=3$, $e_0=(1,0,0)$ and the
truncated forward shift $t_0(x_1,x_2,x_3)=(0,x_1,x_2)$.
For $n\ge1$, suppose the matrices through stage $n-1$ have been
constructed. Put
\[
       \epsilon_n=2^{-n-4}\min\{1,\mu_1,\ldots,\mu_{n-1}\}
                      \qquad(n\ge1).
\]
The minimum is one at $n=1$, and $0<\epsilon_n<1$ at every
stage because all earlier $\mu_j$ are positive. Apply the
construction of Proposition~\ref{finite} with $d=d_{n-1}$,
$t=t_{n-1}$, $e=e_{n-1}$ and $\epsilon=\epsilon_n$. Thus
\[
 R_n=\max\{2,\max_{0\le k\le d_{n-1}}\|t_{n-1}^k\|\},\quad
 B_n=R_n+1,\quad \eta_n=\epsilon_n/(32B_n^4).
\]
Take $\lambda=\eta_n^{-1}$. With $u$ chosen there, let $P_n$
be the first integer $P>4d_{n-1}$ satisfying the four final
inequalities, including the one for $b$. They hold for all
sufficiently large $P$. Set
\[
 \KK_n=E,\quad d_n=\dim\KK_n=2d_{n-1}P_n,\qquad t_n=U.
\]
Write $J_{n,\sigma}:\KK_{n-1}\to\KK_n$, $D_n:\KK_n\to\KK_n$
and $b_n\in\KK_n$ for the maps $J_\sigma,D$ and the unit
vector $b$ at this stage. Put $e_n=J_{n,-}e_{n-1}$.
The vector $e_n$ is a unit vector and its iterates of orders
$0,\ldots,d_n-1$ are the chain basis. Thus the hypotheses on $t,e$
hold at the next stage. For this fixed chain take $\mu_n$ to be
the positive minimum in Lemma~\ref{pairtest}. Its size is needed
only in later choices. For $j>n\ge1$ we have
$\epsilon_j\le 2^{-j-4}\min(1,\mu_n)$, and
$\sum_{j>n}2^{-j-4}=2^{-n-4}$. Consequently
the tails $\delta_n=\sum_{j>n}\epsilon_j$ for $n\ge0$ satisfy
\begin{equation}\label{tail}
 \delta_0\le1/16,\qquad
 \delta_n\le2^{-n-4}\min(1,\mu_n)\le\mu_n/32\quad(n\ge1).
\end{equation}

\subsection*{The diagonal embeddings}
If we embedded each old vector into the first copy alone,
the projection onto the second in \eqref{pairs} would vanish
for these vectors. We want to be able to recover the old vector
from either copy. Giving the copies equal weights and preserving
the norm leads to the factor $1/\sqrt2$. Following
\cite[Section~5]{BCNR}, for $n\ge1$ define
$V_n:\KK_{n-1}\to\KK_n$ by $V_n=(J_{n,-}+J_{n,+})/\sqrt2$.
For $\sigma,\tau\in\{-,+\}$ the product
$J_{n,\sigma}^*J_{n,\tau}$ is the identity for equal signs and
zero otherwise. Hence
\[
 V_n^*V_n=I,\qquad \sqrt2 J_{n,\pm}^*V_n=I,\qquad
 D_n V_n=V_nt_{n-1}.
\]
The inclusion of $\KK_{n-1}$ in $\KK_n$ is $V_n$.
In particular, the image of $e_{n-1}$ under this inclusion
is the normalized sum of its two copies, whereas the cyclic vector
$e_n$ is its first copy alone.

For $m>n\ge0$ let $I_{m,n}=V_m\cdots V_{n+1}:\KK_n\to\KK_m$
and set $I_{n,n}=I_{\KK_n}$.
Identifying $x\in\KK_n$ with $I_{m,n}x$ preserves its norm and
all inner products, since every $V_j$ is an isometry. We can
therefore add vectors and take their inner products at any common
later stage. Let $\HH$ be the completion of this increasing union.
It is separable because the union of countable dense sets in the
$\KK_n$ is dense, and it is infinite-dimensional since $d_n\to\infty$.

Write $\Pi_n$ for the orthogonal projection of $\HH$ onto $\KK_n$,
also viewed as an operator on $\HH$. For $x\in\HH$, best approximation
gives $\|x-\Pi_nx\|\le\|x-y\|$ for $y\in\KK_r$ and $n\ge r$.
Density yields $\Pi_nx\to x$ for all $x\in\HH$.

\subsection*{Passing the initial means to the limit}
We need strong convergence of each fixed power. This will let
us pass to the limit in each finite average before taking the
supremum over its length. We first obtain a common norm bound
from the averages at the finite stages.

Since $t_0$ is a contraction and the one-term mean equals one
on unit vectors, $M(t_0)=1$. Induction in \eqref{meanbound} gives
\[
      M(t_n)\le\sqrt2+\sum_{j=1}^n\epsilon_j\le\sqrt2+1/16 .
\]
The two-term mean gives
$\|x\|^2+\|t_n x\|^2\le2M(t_n)^2\|x\|^2$.
Thus $S_n=t_n\Pi_n$, viewed on $\HH$, satisfies
$\|S_n\|\le C_0=\sqrt2(\sqrt2+1/16)$.
By \eqref{package},
\[
 \|t_n V_n-V_nt_{n-1}\|=\|(t_n-D_n)V_n\|
                   \le\eta_n\le\epsilon_n .
\]
For $y\in\KK_r$ and $m>\ell\ge r$ we have
$(S_j-S_{j-1})y=(t_jV_j-V_jt_{j-1})I_{j-1,r}y$
under the identifications whenever $\ell<j\le m$. Hence
\[
 \|(S_m-S_\ell)y\|\le\|y\|\sum_{j=\ell+1}^m\epsilon_j
                  \le\delta_\ell\|y\|.
\]
For arbitrary $x\in\HH$ it follows that
\[
 \|(S_m-S_\ell)x\|\le 2C_0\|x-y\|+\delta_\ell\|y\|.
\]
First approximating $x$ by a fixed $y$ in the union and then
letting $\ell$ increase shows that $(S_mx)$ is Cauchy. Its limit
$Tx$ defines a complex linear operator with $\|T\|\le C_0$.

For $k\ge1$, $S_m^k=t_m^k\Pi_m$ because $t_m$ maps $\KK_m$
into itself. The estimate
\[
 \|S_m^{k+1}x-T^{k+1}x\|
 \le C_0\|S_m^kx-T^kx\|+\|(S_m-T)T^kx\|
\]
gives $t_m^k\Pi_m x\to T^kx$ by induction for every fixed $k$,
with $k=0$ covered by $\Pi_m x\to x$. For each fixed $N$,
\[
 \frac1N\sum_{k<N}\|T^kx\|^2
 =\lim_{m\to\infty}\frac1N\sum_{k<N}\|t_m^k\Pi_mx\|^2
 \le(\sqrt2+1/16)^2\|x\|^2 .
\]
Only now do we take the supremum, obtaining $M(T)\le\sqrt2+1/16$.

\subsection*{A polynomial chosen at a finite stage}
The calculation at $k=P-1$ on page~\pageref{spike} gives
$\|U^{P-1}\|\ge\lambda^d\|t^{d-1}e\|/u$, although
$|z^{P-1}|_1=1$. A bound on the coefficients alone would
therefore tell us too little about the norm of our test.
At level $n$ we shall also know $\|p(t_n)\|$. From then on,
all powers in $p$ will be short at every enlargement. This
lets us preserve the action on $\KK_n$ and control the norm
on the whole space by two different estimates. We follow
\cite[Proposition~5.3(b)]{BCNR}.

\begin{lemma}\label{transfer}
Let $n\ge0$ and $p\in\CC[z]$ with $\deg p\le d_n$ and
$|p|_1\le1$. Then
\begin{equation}\label{pass}
 \|p(T)|_{\KK_n}-p(t_n)\|\le\delta_n,\qquad
 \|p(T)\|\le\max\{2,\|p(t_n)\|\}+\delta_n .
\end{equation}
The first estimate is for maps from $\KK_n$ into $\HH$.
\end{lemma}
\begin{proof}
Fix $p(z)=\sum_{k=0}^{d_n}a_k z^k$, padding its coefficients
by zeros. For $j>n$ we have $d_n\le d_{j-1}$, so \eqref{package}
applies to every power in $p$. In particular
\[
 \|p(t_j)-p(D_j)\|\le\sum_{k=0}^{d_n}|a_k|\|t_j^k-D_j^k\|
 \le |p|_1\eta_j\le\epsilon_j .
\]
Since $D_j^k V_j=V_j t_{j-1}^k$ also for $k=0$,
\[
 \|p(t_j)V_j-V_jp(t_{j-1})\|
   =\|(p(t_j)-p(D_j))V_j\|\le\epsilon_j .
\]
On the two copies $p(D_j)$ is the direct sum of the old actions.
On their orthogonal complement its norm is at most $2|p|_1\le2$
by \eqref{package}. Consequently
\[
 \|p(t_j)\|\le\max\{2,\|p(t_{j-1})\|\}+\epsilon_j .
\]
Iterating this inequality bounds $\|p(t_m)\|$ by
$\max\{2,\|p(t_n)\|\}+\sum_{j=n+1}^m\epsilon_j$ for $m>n$.
For the estimate on the old space, cancellation of consecutive terms
gives the identity
\[
 \begin{aligned}
 &p(t_m) I_{m,n}- I_{m,n}p(t_n)\\
 &\qquad=\sum_{j=n+1}^m I_{m,j}
       \big(p(t_j)V_j-V_jp(t_{j-1})\big) I_{j-1,n}.
 \end{aligned}
\]
The isometries have norm one, so the left side has norm at most
$\sum_{j=n+1}^m\epsilon_j$. For this fixed $p$ we have
\[
 p(t_m)\Pi_m=p(S_m)-p(0)(I-\Pi_m)\ \longrightarrow\ p(T)
       \quad\text{strongly}
\]
by the convergence of the powers. For $x\in\KK_n$ the telescoping
bound therefore gives $\|p(T)x-p(t_n)x\|\le\delta_n\|x\|$.
For any $x\in\HH$ the global estimate gives
\[
 \|p(T)x\|=\lim_m\|p(t_m)\Pi_m x\|
          \le\big(\max\{2,\|p(t_n)\|\}+\delta_n\big)\|x\|.
\]
Taking the supremum over unit vectors in the respective domains
proves \eqref{pass}.
\end{proof}

\section{Real cyclicity and the spectral point}\label{paths}

The projection bounds in \eqref{pairs} have fixed thresholds.
The final error in the pairing, however, must be smaller
than $\mu_n/2$. We use two levels of approximation
as in \cite[Lemma~5.4 and Proposition~5.5]{BCNR}. An approximation at the first level will ensure the projection
bounds on many copies at every later level. We can then take
the second level so far out that the error on the input vector
is as small as the fixed $\mu_n$ requires.

\begin{proof}[Direct proof of Theorem~\ref{main}]
Fix unit vectors $\xi,\zeta\in\HH$.
Choose $n\ge1$ with
\[
 a=\Pi_{n-1}\xi,\quad b=\Pi_{n-1}\zeta,\qquad
 \|\xi-a\|,\|\zeta-b\|<1/8 .
\]
Fix $n$ and its positive $\mu_n$. We seek a pairing at least
$\mu_n/2$ before the errors are subtracted. We shall obtain
a test $p_N$ with $\|p_N(t_N)\|<2$, hence
$\|p_N(T)\|\le 2+\delta_N<3$ by Lemma~\ref{transfer}.
To keep the contribution of the input error at most
$\mu_n/8$, choose $N>n$ with
$\|\xi-\Pi_N\xi\|\le\mu_n/24$. This is possible since
$\Pi_N\xi\to\xi$.
Write $v=\Pi_N\xi$, $w=\Pi_N\zeta$,
$a'=V_na$ and $b'=V_nb$. Under each diagonal embedding the
component on each copy is multiplied by $1/\sqrt2$. After
$N-n$ such steps the factor is $1/\sqrt m$, where $m=2^{N-n}$.
We undo it on each copy. For each of the $m$
paths $s=(s_{n+1},\ldots,s_N)\in\{-,+\}^{N-n}$ define
\[
 J_s=J_{N,s_N}\cdots J_{n+1,s_{n+1}}:\KK_n\to\KK_N,\qquad
 W_s=\sqrt m\,J_s^*:\KK_N\to\KK_n .
\]
The isometries $J_s$ have
pairwise orthogonal ranges. At the last index where two paths
differ the corresponding copies are orthogonal, and the subsequent
common isometries preserve orthogonality. Expanding the product
$V_N\cdots V_{n+1}$ and using $J_s^*J_t=0$ for distinct paths
gives
\[
 I_{N,n}=m^{-1/2}\sum_sJ_s,\qquad W_s I_{N,n}=I_{\KK_n}.
\]
For a single path the norm of $W_s$ is $\sqrt m$, so a
pointwise estimate could lose what we gained by approximation.
Averaging the squares cancels this factor. Indeed,
$W_sv-a'=\sqrt m\,J_s^*(v-I_{N,n}a')$.
As $I_{N,n}a'$ represents $a$ in $\KK_N$, we have
$v-I_{N,n}a'=\Pi_N(\xi-a)$. Bessel's inequality therefore yields
\[
 \frac1m\sum_s\|W_sv-a'\|^2
  =\sum_s\|J_s^*\Pi_N(\xi-a)\|^2\le\|\xi-a\|^2<1/64 .
\]
Replacing $\xi,a,v,a'$ by $\zeta,b,w,b'$ gives
$m^{-1}\sum_s\|W_sw-b'\|^2<1/64$. If $r$ paths satisfy
$\|W_sv-a'\|\ge1/4$, then $r/(16m)<1/64$, so $r<m/4$.
The same bound holds for the paths with $\|W_sw-b'\|\ge1/4$.
Thus on at least half the paths both distances are less than $1/4$.

On each such path $\|W_sv\|,\|W_sw\|\le1+1/4$. The identities
$\sqrt2 J_{n,\pm}^*V_n=I$ give
\[
 \begin{aligned}
 \|\sqrt2 J_{n,-}^*W_sv\|&\ge\|a\|-\sqrt2\|W_sv-a'\|,\\
 \|\sqrt2 J_{n,+}^*W_sw\|&\ge\|b\|-\sqrt2\|W_sw-b'\|.
 \end{aligned}
\]
Both right sides exceed $7/8-\sqrt2/4>1/2$ because the original
projection errors are less than $1/8$. This verifies \eqref{pairs}.
Choose $p_s$ by Lemma~\ref{pairtest} at stage $n$ for the pair
$W_sv,W_sw$ on these paths, and put $p_s=0$ on the others.
Define an operator on $\KK_N$ by
\[
                   L_N=\sum_s J_s p_s(t_n)J_s^* .
\]
For $y\in\KK_N$, orthogonality and $\|p_s(t_n)\|\le1$ give
\[
 \|L_N y\|^2=\sum_s\|p_s(t_n)J_s^*y\|^2
             \le\sum_s\|J_s^*y\|^2\le\|y\|^2 .
\]
Since $J_s^*=m^{-1/2}W_s$, at least half the terms in the
following average are at least $\mu_n$ and the others are zero.
\begin{equation}\label{positive}
 \Re\ip{L_Nv}{w}
 =\frac1m\sum_s\Re\ip{p_s(t_n)W_sv}{W_sw}\ge\mu_n/2 .
\end{equation}

\smallskip
\noindent\emph{Combining the polynomials.}
The operator $L_N$ gives the pairing we want, but was defined
by a separately chosen complex test on each copy. We combine two tests
at a time, starting with paths differing only in $s_{n+1}$.
All pairs at the same level act on orthogonal summands, so
the cost at one level will be the largest error there.

For $n\le j\le N$ index the operators $B_{j,\tau}$ on $\KK_j$
and the test polynomials $q_{j,\tau}$ in dimension $d_j$ by the
remaining signs $\tau=(s_{j+1},\ldots,s_N)\in\{-,+\}^{N-j}$.
At $j=N$ the only index is the empty sequence $\varnothing$.
Write $(\sigma,\tau)$ for $\tau$ with sign $\sigma$ prefixed.
At $j=n$ set
$B_{n,s}=p_s(t_n)$ and $q_{n,s}=p_s$. For $n<j\le N$ put
\[
 B_{j,\tau}=\sum_{\sigma=\pm}
    J_{j,\sigma} B_{j-1,(\sigma,\tau)} J_{j,\sigma}^* .
\]
The two polynomials $q_{j-1,(\sigma,\tau)}$ are tests in dimension
$d_{j-1}$. Applying Lemma~\ref{four} at stage $j$ gives a real
test $q_{j,\tau}$ in dimension $d_j$ satisfying
\[
 \left\|q_{j,\tau}(t_j)-
  \sum_{\sigma=\pm}J_{j,\sigma}q_{j-1,(\sigma,\tau)}(t_{j-1})
                              J_{j,\sigma}^*\right\|
 \le 3\epsilon_j/4 .
\]
Thus the next application again has admissible inputs.
For $n\le j\le N$ let $E_j=\max_\tau\|q_{j,\tau}(t_j)-B_{j,\tau}\|$.
For errors $F_-,F_+$ on $\KK_{j-1}$ the operator
$\sum_\sigma J_{j,\sigma}F_\sigma J_{j,\sigma}^*$ acts as their
orthogonal direct sum and is zero on the complement. Its norm is
$\max_\sigma\|F_\sigma\|$. Thus $E_n=0$ and subtraction of
$B_{j,\tau}$ gives $E_j\le3\epsilon_j/4+E_{j-1}$ for $n<j\le N$.
Summing yields
\[
 E_N\le\frac34\sum_{j=n+1}^N\epsilon_j\le\delta_n-\delta_N .
\]
In the expansion of
$B_{N,\varnothing}$ the factors on the left of $p_s(t_n)$ are
$J_{N,s_N}\cdots J_{n+1,s_{n+1}}=J_s$, and those on the right
are $J_s^*$. Hence $B_{N,\varnothing}=L_N$. Since $N>n$, the
last polynomial $p_N=q_{N,\varnothing}$ is real and satisfies
\begin{equation}\label{combined}
      \|p_N(t_N)-L_N\|\le\delta_n-\delta_N .
\end{equation}

\smallskip
\noindent\emph{The final pairing.}
We have $\|p_N(t_N)\|\le1+\delta_n<2$. The polynomial $p_N$
satisfies $|p_N|_1\le1$ and has degree less than $d_N$ if nonzero.
Combining Lemma~\ref{transfer} at stage $N$ with \eqref{combined} gives
\[
 \|p_N(T)\|\le3,\qquad
 \|p_N(T)|_{\KK_N}-L_N\|\le\delta_N+(\delta_n-\delta_N)=\delta_n .
\]
For this single polynomial the exact decomposition is
\[
 p_N(T)\xi=L_Nv+
   \big(p_N(T)|_{\KK_N}-L_N\big)v+p_N(T)(\xi-v).
\]
The last two terms have norms at most $\delta_n\|v\|$ and
$3\|\xi-v\|$. The first lies in $\KK_N$, so
$\ip{L_Nv}{\zeta}=\ip{L_Nv}{w}$. Thus we need no bound on
$\|\zeta-\Pi_N\zeta\|$ in terms of $\mu_n$. Since $\|v\|\le1$
and $\|\zeta\|=1$,
the choice of $N$, \eqref{tail} and \eqref{positive} give
\[
 \begin{aligned}
 \Re\ip{p_N(T)\xi}{\zeta}
 &\ge\Re\ip{L_Nv}{w}-\delta_n-3\|\xi-v\|\\
 &\ge\mu_n/2-\mu_n/32-3\mu_n/24
     =11\mu_n/32>0 .
 \end{aligned}
\]
If the closed real span of the orbit of $\xi$ were proper,
its real orthogonal complement would contain a unit $\zeta$,
contradicting this inequality. Real scaling handles every
nonzero input.

\smallskip
\noindent\emph{The spectral point and the power bound.}
The polynomial $p(z)=z$ has $|p|_1=1$ and degree $1\le d_n$.
For the unit vector $b_n\in\KK_n$ of \eqref{longbound},
Lemma~\ref{transfer} gives
\[
 \|(T-I)b_n\|\le\|(T-t_n)b_n\|+\|(t_n-I)b_n\|
                 \le\delta_n+\epsilon_n\longrightarrow0.
\]
If $T-I$ were invertible, we would have
$1\le\|(T-I)^{-1}\|\|(T-I)b_n\|\to0$. Hence
$1\in\sigma(T)$. By Lemma~\ref{square}, the operator $A=f(T)$
satisfies
\[
 \sup_{m\ge0}\|A^m\|\le\sqrt{3/2}\,(\sqrt2+1/16)<2,
 \qquad I-T=(I-A)^2.
\]
For the strict bound we used $\sqrt{3/2}<5/4$ and
$\sqrt2<3/2$, giving a product less than $125/64<2$.
If $I-A$ were invertible, its square $I-T$ would be invertible.
Thus $1\in\sigma(A)$ and power boundedness gives $r(A)=1$.
Finally $T=2A-A^2$, so for every
real polynomial $p$ we have $p(T)=q(A)$ with
$q(z)=p(2z-z^2)\in\RR[z]$. Thus the real polynomial orbit of
each nonzero vector under $A$ contains a dense set. Its closure
is $\HH$, so a closed real $A$-invariant subspace containing
that vector must be $\HH$. This proves the theorem.
\end{proof}

\appendix
\section{Comparison with fractional powers}\label{comparison}
For a bounded operator $T$ on a nonzero complex Hilbert space with
$M(T)<\infty$, we show that the series of Lemma~\ref{square}
gives precisely $I-(I-T)^{1/2}$ in the sectorial calculus.
First we check the resolvent hypothesis of Dungey's theorem.
Then we identify the two operators by comparing coefficients.

Write
$M=M(T)<\infty$. The initial mean with $N=k+1$ gives
$\|T^k\|\le M\sqrt{k+1}$. For $|\lambda|>1$ the series
$\sum_{k\ge0}\lambda^{-k-1}T^k$ therefore converges in norm.
Multiplication of its partial sum through $\ell$ by $\lambda I-T$
on either side gives $I-\lambda^{-\ell-1}T^{\ell+1}\to I$.
For every vector $x$, Cauchy--Schwarz gives $\sum_{k<N}\|T^kx\|\le NM\|x\|$.
Writing $r=|\lambda|^{-1}$ and using
$(1-r)\sum_{N>k}r^{N-1}=r^k$ gives
\[
 \sum_{k\ge0}r^{k+1}\|T^kx\|
 =r(1-r)\sum_{N\ge1}r^{N-1}\sum_{k<N}\|T^kx\|
 \le\frac{rM\|x\|}{1-r}=\frac{M\|x\|}{|\lambda|-1}.
\]
Here $\sum_{N\ge1}Nr^{N-1}=(1-r)^{-2}$.
The same bound holds for each partial sum on $x$. Taking the
supremum over unit vectors gives the Kreiss resolvent condition
\[
 \sup_{|\lambda|>1} (|\lambda|-1)\|(\lambda I-T)^{-1}\|\le M.
\]
By Dungey \cite[preprint, Section~7, pp.~21--22, Theorem~7.2]{D},
$V=I-T$ has a bounded sectorial square root $R_0=V^{1/2}$
with $R_0^2=V$, and $I-R_0$ is power bounded. Every nonzero
$\lambda\in\sigma(R_0)$ satisfies $|\arg\lambda|\le\pi/4$
with the principal argument. In particular $-1\notin\sigma(R_0)$.

Kato's resolvent formula in the proof of Theorem~7.1 there, with
$\alpha=1/2$ and $\lambda=1$, has denominator
$(1+\ii\sqrt s)(1-\ii\sqrt s)=1+s$. It gives
\[
 (I+R_0)^{-1}=\frac1\pi\int_0^\infty
     \frac{\sqrt s}{1+s}\big((1+s)I-T\big)^{-1}\,ds .
\]
The bound just proved dominates the integrands for the partial
resolvent sums in operator norm by $M/(\pi\sqrt s(1+s))$, integrable
at both endpoints. Dominated convergence therefore gives
$(I+R_0)^{-1}=\sum_{k\ge0}b_k T^k$ in norm, where
\[
 b_k=\frac1\pi\int_0^\infty\frac{\sqrt s}{(1+s)^{k+2}}\,ds.
\]
Putting $s=\tan^2\theta$ gives
$b_0=(2/\pi)\int_0^{\pi/2}\sin^2\theta\,d\theta=1/2$.
The function $s^{3/2}(1+s)^{-k-2}$ vanishes at both endpoints.
Integrating its derivative and writing $s=(1+s)-1$ gives
\[
 0=\tfrac32 b_k-\frac{k+2}{\pi}
      \int_0^\infty\frac{\sqrt s\,((1+s)-1)}{(1+s)^{k+3}}\,ds
   =\tfrac32 b_k-(k+2)(b_k-b_{k+1}).
\]
Hence
$b_{k+1}/b_k=(2k+1)/(2k+4)$, the ratio for the coefficients
$[z^{k+1}]f$ in Lemma~\ref{square} with $m=1$. The initial values agree, so
$b_k=[z^{k+1}]f$. Since $R_0^2=V$, this proves
\[
 A=T(I+R_0)^{-1}=(I-R_0)(I+R_0)(I+R_0)^{-1}=I-R_0.
\]

\needspace{18\baselineskip}
\subsection*{A related restriction on the coefficients}
There is also a connection with the choice of the square root.
For the series $g$ considered before Lemma~\ref{square}, the
conditions \eqref{dom} and $Q(g(z))=z$ gave $Q'(1)=0$.
For $0<r<1$ we have $Q'(g(r))g'(r)=1$ and $g'(r)>0$.
Consequently, by monotone convergence,
\[
             \sum_{k\ge1} k\beta_k
      =\lim_{r\uparrow1}g'(r)=+\infty .
\]
Dungey \cite[preprint, Theorem~4.1, (III) and (10)]{D} obtains
the same restriction under a different hypothesis. For the
probability distribution with mass $\beta_k$ at $k\ge1$ and
zero mass at $0$, his hypothesis is that $g(B)$ be a Ritt
operator for every power bounded operator $B$ on every complex
Banach space. Here $g(B)$ is defined by a norm convergent series
since $\sum_k\beta_k\|B^k\|\le\sup_k\|B^k\|$. A Ritt operator
$F$ is power bounded and satisfies
$\sup_{n\ge1}n\|F^n-F^{n+1}\|<\infty$.
Our argument used just the scalar identity and the estimate
on the coefficients.
\needspace{33\baselineskip}

\section*{AI Declaration}

I have described in Section 1 how ChatGPT (Astra) came to play a valuable role in the final stages of this investigation.

\end{document}